\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype,amssymb,mathtools,booktabs}
\usepackage[a4paper,margin=1.15in]{geometry}
\usepackage[hidelinks]{hyperref}

\newcommand{\LeoName}{Leo Ubbiali}
\hypersetup{pdftitle={Thirty-four points contain a five-cap or a convex heptagon},pdfauthor={Mack Grenfell, Wilhelm Klopp, Dave Askey, Josh McStay, Johann Klopp, James Robert Brisbourne, Lorenz Köbis, Lukas Koebis, \LeoName}}

\newtheorem{theorem}{Theorem}

\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\In}{\operatorname{In}}
\newcommand{\Out}{\operatorname{Out}}

\title[Thirty-four points contain a five-cap or a convex heptagon]{Thirty-four points contain a five-cap\\ or a convex heptagon}
\author{Mack Grenfell}
\author{Wilhelm Klopp}
\author{Dave Askey}
\author{Josh McStay}
\author{Johann Klopp}
\author{James Robert Brisbourne}
\author{Lorenz K\"obis}
\author{Lukas Koebis}
\author{\LeoName}
\date{25 December 2026}

\subjclass[2020]{52C10, 05D10, 68V05}
\keywords{Erd\H{o}s--Tuza--Valtr conjecture, Erd\H{o}s--Szekeres problem, convex heptagon, cups and caps, transversal, SAT solver}

\begin{document}
\begin{abstract}
We prove that every $34$ points in the plane, no three on a line and with distinct abscissae, contain a five-cap or the vertices of a convex heptagon. So a set with neither has at most $33$ points. The best bound we know of was $36$, and Erd\H{o}s, Tuza and Valtr conjectured $26$. The proof uses one external theorem, due to Schroeder: a set that contains no six-cup either has at most $25$ points. It is computer-assisted, and we cite it without having verified it. So in a set of $34$ points with neither a five-cap nor a convex heptagon, at least nine points are needed to meet all six-cups. A network flow then gives seven six-cups that share few points. An exchange argument sorts them, and twenty propositional formulas, which a SAT solver found unsatisfiable, exclude them. AI systems found the proof and checked it. No person has checked it, and it has not been peer reviewed.
\end{abstract}
\maketitle

\section{Introduction}\label{intro}

Give the points of a finite planar set distinct abscissae and order them from left to right. A \emph{$k$-cup} is a set of $k$ points in convex position on the graph of a convex function. A \emph{$k$-cap} is defined in the same way with a concave function. A \emph{convex heptagon} in a set is a subset of seven points in convex position. Other points may lie inside it.

Let $N(n,a,b)$ be the largest number of points in a set, no three on a line and with distinct abscissae, that contains no $a$-cap, no $b$-cup and no $n$ points in convex position. Erd\H{o}s, Tuza and Valtr \cite{ETV} conjectured, in the form of \cite[Conjecture~2]{B}, that for $a,b\le n\le a+b-2$
\[
N(n,a,b)=\sum_{i=n-b}^{a-2}\binom{n-2}{i}.
\]
By a theorem of theirs, see \cite[Theorem~1.5]{B}, the conjecture is equivalent to the conjecture of Erd\H{o}s and Szekeres \cite{ES35,ES60} that every $2^{n-2}+1$ points, no three on a line, contain a convex $n$-gon.

We study $N(7,5,7)$. A seven-cup is a convex heptagon, so this is the largest size of a set that contains neither a five-cap nor a convex heptagon. The conjectured value is $\binom50+\binom51+\binom52+\binom53=26$. The construction of Erd\H{o}s, Tuza and Valtr gives $N(7,5,7)\ge26$, and an explicit set of $26$ points is reported in \cite[Section~6]{KPH}. The best upper bound we know of was $N(7,5,7)\le36$, in the repository \cite{Cu}. It is computer-assisted too.

\begin{theorem}\label{main}
$N(7,5,7)\le33$. That is, every $34$ points in the plane, no three on a line and with distinct abscissae, contain a five-cap or a convex heptagon.
\end{theorem}

The only external theorem in the proof is the following one.

\begin{theorem}[Schroeder {\cite[Theorem~5.2]{Sch}}]\label{twentyfive}
Every $26$ points in the plane, no three on a line and with distinct abscissae, contain a five-cap, a six-cup or a convex heptagon.
\end{theorem}

The reflection $(x,y)\mapsto(x,-y)$ exchanges cups and caps. So Theorem~\ref{main} also holds with a five-cup in place of the five-cap.

\subsection*{What the result rests on}
Theorem~\ref{main} rests on the arguments below, on twenty unsatisfiable formulas (Section~\ref{formulas}) and on Theorem~\ref{twentyfive}. The proof of that theorem in \cite{Sch} is computer-assisted. It is written in Lean, uses native evaluation (\texttt{native\_decide}), and has not been peer reviewed. Independent computations of the same bound are reported in \cite{Go,Da,Cu}. They have not been peer reviewed either. We cite the theorem and have not verified any of these proofs. The proof in the present paper was found and checked by AI systems. No person has checked it.

\subsection*{Plan}
The method is that of \cite{G}, where $22$ points were shown to meet all six-cups of a set without six-caps and convex heptagons. Suppose that a set $P$ of $34$ points contains no five-cap and no convex heptagon. By Theorem~\ref{twentyfive}, eight points never meet all six-cups of $P$. We leave out the six-cups that end at one of the last two points. The others cannot be met by six points, and a network flow gives seven of them that share few points. Six formulas show that the seven ends are not all of the general kind, which we call positive. So exactly one of them is special. We then sort the first and the last edges of the seven six-cups by exchanges, and distinguish fourteen cases by the starts of the other six. One formula excludes each case.

\section{Definitions and basic facts}\label{basic}

From here on $P$ is a finite set of points in the plane, no three on a line and with distinct abscissae, that contains no five-cap and no convex heptagon. We write $x<y$ if $x$ lies to the left of $y$. For $x<y<z$ in $P$ let $[x,y,z]$ be the sign of the triple, positive if it is a cup and negative if it is a cap. Equivalently, $[x,y,z]$ is positive if and only if the slope of $xy$ is smaller than that of $yz$. A set of at least three points is a cup or a cap if and only if its consecutive triples all have the corresponding sign. Two points form both a cup and a cap.

\smallskip\noindent\textbf{Four signs.} \emph{For $i<j<k<l$ the sequence $[i,j,k],[i,j,l],[i,k,l],[j,k,l]$ changes sign at most once.} The first three signs compare the slopes of $ij,ik,il$ in pairs. The patterns $+,-,+$ and $-,+,-$ would order these slopes in a cycle, so they do not occur. The last three signs compare the slopes of $il,jl,kl$, with the same conclusion. The only other sequences with two changes or more are $+,-,-,+$ and $-,+,+,-$. If the first and the last sign agree, then $i,j,k,l$ is a cup or a cap, and all four signs agree.

\smallskip\noindent\textbf{Bans.} There is no seven-cup. A cup and a cap with the same two endpoints are together in convex position, the cup below and the cap above the common chord. So \emph{they have at most $8$ points in total, where the endpoints are counted twice.}

\smallskip\noindent\textbf{Chord.} If a six-cup runs from $a$ to $e$ and $a<i<e$, then $[a,i,e]$ is positive. Otherwise the six-cup and the cap $a,i,e$ have nine points in total.

\smallskip\noindent\textbf{Nonextension.} If $a,b$ are the first two points of a six-cup and $g<a$, then $[g,a,b]$ is negative, as there is no seven-cup. If $a,b$ are the last two points and $b<g$, then $[a,b,g]$ is negative.

\smallskip\noindent\textbf{Reflection.} The reflection $(x,y)\mapsto(-x,y)$ reverses the order of $P$ and keeps cups and caps. It exchanges the first and the last point of each cup. The hypotheses on $P$ do not change. So every statement below has a mirror statement.

\smallskip\noindent\textbf{Ranks.} For $x<y$ let $I(x,y)$ and $D(x,y)$ be the largest numbers of edges in a cup and in a cap of $P$ with last edge $xy$. Let $O(x,y)$ and $W(x,y)$ be the same numbers for cups and caps with first edge $xy$. All four are at least $1$. Two cups, one that ends with the edge $xy$ and one that begins with it, join to a cup, and the same holds for caps. As there is no cup with six edges and no cap with four edges,
\begin{equation}\label{sums}
I(x,y)+O(x,y)\le6,\qquad D(x,y)+W(x,y)\le4 .
\end{equation}

\section{Low starts and low ends}\label{low}

A \emph{start} is the first point of a six-cup of $P$, and an \emph{end} is the last point of one. A point can be both. We call a point $y$ \emph{low on the left} if $[i,j,y]$ is negative for all $i<j<y$ in $P$. A start is \emph{low} if it is low on the left, and \emph{positive} otherwise. By reflection, an end $e$ is \emph{low} if $[e,i,j]$ is negative for all $e<i<j$ in $P$, and \emph{positive} otherwise. These notions refer to all of $P$ and do not change when we pass to a smaller family of six-cups.

The \emph{height} $h(y)$ is the largest number of edges in a cap of $P$ with last point $y$. It is $0$ if $y$ is the first point of $P$. For an end $e$, the mirror notion is the largest number $g(e)$ of edges in a cap of $P$ with first point $e$. We also call it the height of $e$.

\begin{lemma}\label{lowlemma}
\begin{enumerate}
\item Every start $s$ has $h(s)\le2$.
\item If $s<t$ and $t$ is low on the left, then $h(t)>h(s)$.
\item There are at most three low starts. They have different heights in $\{0,1,2\}$, which increase from left to right.
\item A low start of height $0$ is the first point of $P$, and a low start of height $1$ is the second point of $P$. A start that is the first or the second point of $P$ is low.
\end{enumerate}
The mirror statements hold for ends.
\end{lemma}
\begin{proof}
(1) Let $s,b$ be the first two points of a six-cup. By nonextension $[g,s,b]$ is negative for all $g<s$. So a cap that ends at $s$ continues to $b$. If it had three edges, we would get a five-cap.

(2) All triples $[w,s,t]$ are negative. So a longest cap that ends at $s$ continues to $t$. If $h(s)=0$, the edge $st$ gives $h(t)\ge1$.

(3) This follows from (1) and (2).

(4) Only the first point of $P$ has height $0$. If $y$ is low on the left and $i<j<y$, then $i,j,y$ is a cap with two edges. So a low start of height $1$ has exactly one point before it. A point with at most one point before it is low on the left, since there is no triple to check.
\end{proof}

So a low end of height $0$ is the last point of $P$, a low end of height $1$ is the last but one, and at most one low end has height $2$.

We write $z_0,z_1,z_2$ for the low starts of height $0,1,2$, if they exist. By (4), $z_0$ and $z_1$ lie before every positive start and before $z_2$.

\section{Systems of paths}\label{paths}

A \emph{transversal} of a family of six-cups is a set of points that meets every member. Let $\tau(G)$ be the smallest size of a transversal of the family $G$.

\smallskip\noindent\textbf{Definition.} A \emph{system of $m$ paths} consists of $m$ six-cups of $P$ with the following properties.
\begin{enumerate}
\item[(F1)] Their starts are different, and their ends are different.
\item[(F2)] Suppose that two of the cups have the same point $v$ at the same position $p\in\{2,3,4,5\}$. Let $i,j$ and $i',j'$ be the neighbours of $v$ on the two cups, with $i,i'<v<j,j'$. Then $i\ne i'$ and $j\ne j'$, and at least one of $[i,v,j']$ and $[i',v,j]$ is negative.
\end{enumerate}

Nothing is said about a point that two of the cups use at different positions. A subfamily of a system of paths is a system of paths.

\begin{lemma}\label{flow}
Let $G$ be a nonempty family of six-cups of $P$ with $\tau(G)\ge m$. Then there is a system of $m$ paths in which every start is the start of a member of $G$ and every end is the end of a member of $G$.
\end{lemma}
\begin{proof}
\emph{The network.} For $p=1,\dots,6$ take a copy $(v,p)$ of every point $v$ that is the $p$-th point of a member of $G$. On $(v,p)$ list, in increasing order between two formal slopes $-\infty$ and $+\infty$, the slopes of all segments at $v$ that are edges of members of $G$ with $v$ in position $p$. Different segments at $v$ have different slopes, as no three points are on a line. Join consecutive slopes on $(v,p)$ by an arc of capacity $1$, directed upwards. If $vw$ joins the points in positions $p$ and $p+1$ of a member of $G$, add an arc of infinite capacity from the slope of $vw$ on $(v,p)$ to the slope of $vw$ on $(w,p+1)$. Add arcs of infinite capacity from a source to $-\infty$ on every $(v,1)$, and from $+\infty$ on every $(v,6)$ to a sink. The network has no directed cycle.

\emph{The cut.} The slopes along a cup increase, so every member of $G$ gives a path from the source to the sink. The lowest arcs on the copies $(v,1)$ form a cut, so there is a cut of finite capacity. A minimum cut consists of arcs of capacity $1$. Every member of $G$ passes through one of them, so the points on whose copies these arcs lie form a transversal of $G$. Hence the minimum cut has capacity at least $m$, and there is an integral flow of value $m$. It splits into $m$ paths, no two of which share an arc of capacity $1$.

\emph{The paths are six-cups.} A path from the source to the sink visits one copy in each position $1,\dots,6$. Let $v_1,\dots,v_6$ be its points. For $2\le p\le5$ it reaches the copy of $v_p$ at the slope of $v_{p-1}v_p$ and leaves it at the slope of $v_pv_{p+1}$. The second slope is not smaller, and it is different, since these are two segments at $v_p$. So $[v_{p-1},v_p,v_{p+1}]$ is positive, and $v_1,\dots,v_6$ is a six-cup. Its first edge is the first edge of a member of $G$, and its last edge is the last edge of a member of $G$.

\emph{The properties.} All paths through $(v,1)$ use its lowest arc, and all paths through $(v,6)$ use its highest arc. This gives (F1). In (F2) the two paths use on $(v,p)$ the arcs between the slopes of $iv$ and $vj$, and the arcs between the slopes of $i'v$ and $vj'$. Both sets are nonempty and they are disjoint. So $i\ne i'$ and $j\ne j'$, and one set lies below the other. Suppose that the slope of $vj$ is not larger than that of $i'v$. These are different segments at $v$, so it is smaller, and $[i',v,j]$ is negative. In the other case $[i,v,j']$ is negative.
\end{proof}

The next two propositions are proved by six formulas in Section~\ref{formulas}.

\begin{proposition}\label{left}
There is no system of six paths in which all ends are positive and all starts except possibly the leftmost one are positive.
\end{proposition}

\begin{proposition}\label{seven}
Let $d\in\{2,3,4,5,6\}$. There is no system of seven paths with starts $s_0<\dots<s_6$ in which all ends are positive, $s_0$ and $s_1$ are the first two points of $P$, $s_d$ is a low start of height $2$, and the other four starts are positive.
\end{proposition}

\begin{lemma}\label{allpositive}
There is no system of seven paths in which all ends are positive.
\end{lemma}
\begin{proof}
Suppose that there is one. Let $S\subseteq\{z_0,z_1,z_2\}$ be the set of low starts among the seven starts.

\emph{Suppose that $S\ne\{z_0,z_1,z_2\}$.} We drop one path. If $z_2\in S$, we drop the path that starts at $z_2$. If $S=\{z_0,z_1\}$, we drop the path that starts at $z_0$. Otherwise $S$ is empty or consists of $z_0$ or $z_1$ alone, and we drop a path with a positive start. In each case at most one low start is left, and it is $z_0$ or $z_1$. By Lemma~\ref{lowlemma}(4) it lies before the positive starts. So the remaining six paths contradict Proposition~\ref{left}.

\emph{Suppose that $S=\{z_0,z_1,z_2\}$.} By Lemma~\ref{lowlemma}, $z_0$ and $z_1$ are the first two points of $P$, so they are the first two of the seven starts. The start $z_2$ is one of the other five, and the remaining four are positive. This contradicts Proposition~\ref{seven}, where $d$ is the position of $z_2$.
\end{proof}

\section{Sorting}\label{sorting}

We call a start $s$ \emph{high} if $h(s)=2$, and an end $e$ \emph{high} if $g(e)=2$. A high start can be low or positive, and so can a high end.

Let $b$ be the second point of a six-cup that starts at $s$. If $s$ is high, then $D(s,b)\ge3$ by nonextension. Conversely, if $D(s,b)\ge3$, then a cap with two edges ends at $s$, so $s$ is high. As there is no five-cap,
\begin{equation}\label{high}
[s,b,t]\text{ is positive for all }t>b\text{ in }P,\text{ if }s\text{ is high.}
\end{equation}

\begin{lemma}\label{sort}
For every system of paths there is a system of paths with the same set of starts and the same set of ends in which
\begin{enumerate}
\item[(S1)] if $s<t$ are high starts of two of the paths, then the second point of the path from $s$ lies before the second point of the path from $t$,
\item[(S2)] if $e<f$ are high ends of two of the paths, then the fifth point of the path to $e$ lies before the fifth point of the path to $f$.
\end{enumerate}
\end{lemma}
\begin{proof}
\emph{Different second points.} Two paths with high starts have different second points. Otherwise both triples in (F2) at the common second point would be positive by \eqref{high}.

\emph{One exchange.} Let $s<t$ be high starts of two of the paths, with second points $b$ and $u$, and suppose that $u<b$. Then $s<t<u<b$. Let $c$ be the third point of the path from $s$. As $s$ is high, there is a cap $x,y,s$ in $P$. By nonextension $[y,s,b]$ is negative.

First, $[s,t,b]$ is negative. Otherwise the four signs of $y<s<t<b$ show that $[y,s,t]$ is negative, since $[y,s,b]$ is negative and $[s,t,b]$ is positive. Then $x,y,s,t$ is a cap and $h(t)\ge3$, against Lemma~\ref{lowlemma}(1).

Secondly, $[s,u,b]$ is positive. Suppose that it is negative. As $[s,b,c]$ is positive, the four signs of $s<u<b<c$ show that $[u,b,c]$ is positive. So $u$ followed by the path from $s$ without $s$ is a six-cup, and $u$ is a start. But $t$ is high, and by nonextension at $t$ a cap with two edges that ends at $t$ continues to $u$. So $h(u)\ge3$, against Lemma~\ref{lowlemma}(1).

We now exchange the two starts. The path from $s$ becomes $s$ followed by the old path from $t$ without $t$, and the path from $t$ becomes $t$ followed by the old path from $s$ without $s$.

\emph{Both are six-cups.} In the four signs of $y<s<u<b$ the second, $[y,s,b]$, is negative and the last, $[s,u,b]$, is positive. So $[y,s,u]$ is negative, and $x,y,s,u$ is a cap. As there is no five-cap, $[s,u,v]$ is positive for all $v>u$, in particular for the next point of the first path. In the four signs of $s<t<b<c$ the first, $[s,t,b]$, is negative and the third, $[s,b,c]$, is positive. So the last, $[t,b,c]$, is positive.

\emph{Both properties remain.} The sets of starts and of ends are the same, which gives (F1). The paths have changed only in their first points, so (F2) can fail only at position $2$, at $u$ or at $b$. The two new paths have different second points. Let a third path begin with $r,u,v'$, and let $v$ be the point after $u$ on the old path from $t$. By (F2) for the old paths $v\ne v'$, and one of $[t,u,v']$ and $[r,u,v]$ is negative. The first is positive by \eqref{high}, so $[r,u,v]$ is negative. This triple is still one of the two in (F2) for the new path $s,u,v,\dots$, and $r\ne s$ as the starts are different. So (F2) holds at $u$. The argument at $b$ is the same, with $s$ and $t$ exchanged.

\emph{Sorting.} List the second points of the paths with high starts in the order of the starts. An exchange swaps two entries that are in the wrong order. This lowers the number of pairs in the wrong order. So finitely many exchanges give (S1). By reflection further exchanges of ends give (S2). They change only the last points of paths. So the pairs of first and second points stay the same, and (S1) remains true.
\end{proof}

A subfamily of a system with (S1) and (S2) has these properties too.

\section{Proof of the theorem}\label{proof}

An \emph{extended system} is a system of seven paths with (S1) and (S2) in which one end $E$ is low of height $2$ and the other six ends are positive. The path to $E$ is the \emph{extra path}. The others are the \emph{ordinary paths}, and $s_0<\dots<s_5$ are their starts. Let $q$ be the start of the extra path. Nothing is said about it except that it differs from the $s_i$. We consider the following cases.
\begin{itemize}
\item[$A$] The starts $s_0,s_1$ are the first two points of $P$, and $s_2,\dots,s_5$ are positive.
\item[$B(d)$] The starts $s_0,s_1$ are the first two points of $P$, the start $s_d$ is low of height $2$, and the other three starts are positive. Here $2\le d\le5$.
\item[$C(d)$] The start $s_d$ is low of height $2$, and all starts except $s_0$ and $s_d$ are positive. Nothing is assumed about $s_0$. Here $1\le d\le5$.
\end{itemize}
In case $B(2)$ let $j$ be the number of the $s_i$ that lie before $q$. As $s_0$ and $s_1$ are the first two points of $P$, we have $2\le j\le6$. We write $B(2,j)$ for the five subcases.

\begin{proposition}\label{fourteen}
There is no extended system in any of the fourteen cases $A$, $B(2,j)$ with $2\le j\le6$, $B(d)$ with $3\le d\le5$, and $C(d)$ with $1\le d\le5$.
\end{proposition}

This is proved by fourteen formulas in Section~\ref{formulas}.

\begin{proof}[Proof of Theorem~\ref{main}]
Suppose that some set of $34$ points, no three on a line and with distinct abscissae, contains no five-cap and no convex heptagon. We take this set as $P$.

\emph{Seven paths.} A set $T$ that meets all six-cups of $P$ has at least nine points. Otherwise $P\setminus T$ has at least $26$ points and contains no five-cap, no six-cup and no convex heptagon, against Theorem~\ref{twentyfive}. Let $u_1<u_2$ be the last two points of $P$, and let $G$ be the family of six-cups of $P$ that end neither at $u_1$ nor at $u_2$. A transversal of $G$ together with $u_1$ and $u_2$ meets all six-cups of $P$, so $\tau(G)\ge9-2=7$. Lemma~\ref{flow} gives a system of seven paths, none of which ends at $u_1$ or $u_2$.

By Lemma~\ref{allpositive} at least one of the seven ends is low. By Lemma~\ref{lowlemma} a low end of height $0$ or $1$ is $u_2$ or $u_1$, and at most one low end has height $2$. So exactly one of the seven ends is low. It has height $2$, and we call it $E$.

By Lemma~\ref{sort} we may assume (S1) and (S2), since the set of ends does not change. Now the seven paths form an extended system. Only at this point do we call the path to $E$ the extra path.

\emph{The cases.} Let $S\subseteq\{z_0,z_1,z_2\}$ be the set of low starts among $s_0,\dots,s_5$. We use that $z_0$ and $z_1$, if they are among these starts, lie before $z_2$ and before all positive ones.

Suppose that $z_2\notin S$. If $|S|\le1$, then all starts except possibly $s_0$ are positive, and the ordinary paths contradict Proposition~\ref{left}. If $S=\{z_0,z_1\}$, then $s_0=z_0$ and $s_1=z_1$ are the first two points of $P$, and we are in case $A$.

Suppose that $z_2\in S$, and let $z_2=s_d$. If $d=0$, then neither $z_0$ nor $z_1$ is in $S$, so $s_1,\dots,s_5$ are positive, and the ordinary paths contradict Proposition~\ref{left}. If $S=\{z_0,z_1,z_2\}$, then $s_0=z_0$, $s_1=z_1$ and $2\le d\le5$, and we are in case $B(d)$. If $d\ge1$ and at most one of $z_0$ and $z_1$ is in $S$, then this one, if there is one, is $s_0$. So all starts except $s_0$ and $s_d$ are positive, and we are in case $C(d)$.

By Proposition~\ref{fourteen} none of these cases occurs.
\end{proof}

\section{The twenty formulas}\label{formulas}

\subsection*{Names and variables}
Each formula describes a configuration by a list of names for points of $P$. The formulas for Propositions~\ref{left} and~\ref{seven} have names for the $6m$ points of a system of $m$ paths. The formulas for Proposition~\ref{fourteen} have names for the points of the six ordinary paths. The formulas for $A$, $B(2,j)$, $B(3)$ and $C(1)$ also have names for the six points of the extra path. In the other cases we do not use the extra path. This leaves out conditions, so it is allowed. In all formulas there are two points $r_0<r_1$ after all positive ends, and in some there are two points $l_0<l_1$ before one of the starts. Different names may stand for the same point, unless the description puts one before the other. In particular, a point can lie on two paths at different positions, and an end of one path can be a start of another.

The variables describe
\begin{itemize}
\item the order and the equality of names, and the signs of triples of names,
\item for two names $i<j$ and a number $r$, whether $I(i,j)$, $D(i,j)$, $O(i,j)$ or $W(i,j)$ is at least $r$. These ranks are taken in all of $P$,
\item whether a cup or a cap with four points, or a cup with five or six points, runs from one name to another, in some cases with a given last edge,
\item for each positive start and each positive end, whether its inner height, defined below, is $2$.
\end{itemize}

A formula contains only clauses that are true for every configuration of the kind it describes. If it is unsatisfiable, there is no such configuration. It does not matter for this whether a satisfying assignment would come from a set of points. We now list the facts that the clauses express.

\subsection*{General facts}
The order is total and transitive, and equal names have equal signs. (The sign of a triple in which two names stand for the same point plays no role, and we take it to be negative.) The four-sign rule, the bans and the chord property hold. A cup with last edge $jk$ grows to a later point $l$ if $[j,k,l]$ is positive, and a cap if it is negative. The inequalities \eqref{sums} hold. If $i<j<k$ and $[i,j,k]$ is positive, then
\begin{equation}\label{grow}
\begin{gathered}
I(j,k)\ge I(i,j)+1,\qquad O(i,j)\ge O(j,k)+1,\\
I(i,k)\ge I(i,j),\qquad O(i,k)\ge O(j,k).
\end{gathered}
\end{equation}
The first line is clear. For $I(i,k)\ge I(i,j)$ let a cup end with $w,i,j$. Then $[w,i,j]$ and $[i,j,k]$ are positive, and by the four signs $[w,i,k]$ is positive. So $k$ can replace $j$. The last inequality is the reflection. If $[i,j,k]$ is negative, the same holds with $D,W$ in place of $I,O$.

\subsection*{Facts on the paths}
All triples of a path are positive. The starts are named in increasing order, the ends are different, and (F2) holds. This includes the extra path, if it is present, except that its start is only known to differ from the other starts. In $B(2,j)$ this start lies after $s_{j-1}$ and, if $j<6$, before $s_j$.

\subsection*{Facts on positive starts and ends}
Let $s$ be a positive start. For every $x<s$ we have $D(x,s)\le2$ by Lemma~\ref{lowlemma}(1), and $W(x,s)\ge2$ by nonextension. Let $A(s)$, the \emph{inner height}, be the largest value of $D(w,s)$ over all $w<s$ with $I(w,s)\ge2$. Such a $w$ exists, since some $[v,w,s]$ is positive. So $A(s)$ is $1$ or $2$. For every $x>s$
\begin{equation}\label{inner}
I(s,x)\ge3\quad\text{or}\quad D(s,x)\ge A(s)+1 .
\end{equation}
To see this, take $w$ with $D(w,s)=A(s)$ and $I(w,s)\ge2$, look at the sign of $[w,s,x]$, and use \eqref{grow}. The mirror statements hold at the positive ends.

In some formulas one positive start $s$ is given two points with $l_0<l_1<s$ and $[l_0,l_1,s]$ positive. It is the second start in Proposition~\ref{left} and in $C(d)$ with $d\ge2$, the start $s_2$ in $C(1)$, and $s_3$ in $B(2,j)$ and in Proposition~\ref{seven} with $d=2$. Let $e$ be the last of the positive ends in the formula. There are points $r_0<r_1$ after $e$ with $[e,r_0,r_1]$ positive, and they lie after all these ends. We do not claim that they lie after $E$.

\subsection*{Facts on low starts}
In Proposition~\ref{seven} and in the cases $A$ and $B$ no point lies before $s_0$, and only $s_0$ lies before $s_1$. At the low start $s=s_d$ of height $2$ all triples $[i,j,s]$ are negative, so $I(i,s)=1$ for all $i<s$. A cap with two edges ends at $s$, say with last edge $ws$. By nonextension it continues to the second point $x$ of the path that starts at $s$, so $D(s,x)\ge3$. For every $j>s$ the sign of $[w,s,j]$ gives $I(s,j)\ge2$ or $D(s,j)\ge3$.

The formulas for Proposition~\ref{fourteen} contain two more facts. As $h(s)=2$, we have $D(i,s)\le2$ for all $i<s$. For $i<k<s$ we have $D(i,k)=1$. Otherwise there is a cap $w,i,k$. As $[i,k,s]$ is negative, $w,i,k,s$ is a cap with three edges, against $h(s)=2$.

\subsection*{Facts on the end of the extra path}
The end $E$ is low of height $2$. So the reflections of the facts on $s_d$ hold: all triples $[E,i,k]$ are negative, $O(E,i)=1$ and $W(E,i)\le2$ for all $i>E$, $W(y,E)\ge3$ for the fifth point $y$ of the extra path, $O(i,E)\ge2$ or $W(i,E)\ge3$ for all $i<E$, and $W(i,k)=1$ for $E<i<k$.

\subsection*{Facts on sorted paths}
Let $b,b'$ be the second points of the paths from $s$ and $s'$. By Section~\ref{sorting}, $s$ is high if and only if $D(s,b)\ge3$. So (S1) says that $D(s,b)\ge3$, $D(s',b')\ge3$ and $s<s'$ imply $b<b'$. In the same way (S2) is written with the condition $W(y,e)\ge3$ for the last edge $ye$ of a path. The formulas for Proposition~\ref{fourteen} contain these conditions for all pairs of paths, the extra path included if it is present.

\smallskip
So every clause is true for the configurations in question. The twenty formulas are unsatisfiable (Table~\ref{sizes}), and this proves Propositions~\ref{left}, \ref{seven} and~\ref{fourteen}.\qed

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}llrrrrrr@{}}
\toprule
&&\multicolumn{3}{c}{formulas of the proof}&\multicolumn{3}{c}{second encoding}\\
\cmidrule(lr){3-5}\cmidrule(l){6-8}
formula & what does not exist & names & clauses & steps & names & clauses & steps\\
\midrule
$L(6)$ & Proposition~\ref{left} & $40$ & $9{,}876{,}510$ & $927{,}018$ & $40$ & $17{,}970{,}213$ & $1{,}635{,}280$\\
\addlinespace
$V(7,2)$ & Proposition~\ref{seven}, $d=2$ & $46$ & $19{,}497{,}131$ & $2{,}384{,}207$ & $46$ & $35{,}224{,}186$ & $2{,}655{,}877$\\
$V(7,3)$ & Proposition~\ref{seven}, $d=3$ & $44$ & $17{,}397{,}514$ & $1{,}281{,}694$ & $46$ & $34{,}496{,}326$ & $4{,}525{,}216$\\
$V(7,4)$ & Proposition~\ref{seven}, $d=4$ & $44$ & $17{,}397{,}717$ & $373{,}726$ & $46$ & $34{,}496{,}551$ & $640{,}182$\\
$V(7,5)$ & Proposition~\ref{seven}, $d=5$ & $44$ & $17{,}397{,}914$ & $759{,}633$ & $46$ & $34{,}496{,}842$ & $25{,}926$\\
$V(7,6)$ & Proposition~\ref{seven}, $d=6$ & $44$ & $17{,}398{,}105$ & $3{,}774$ & $46$ & $34{,}497{,}199$ & $36{,}242$\\
\addlinespace
$A$ & Proposition~\ref{fourteen} & $44$ & $18{,}841{,}906$ & $2{,}206{,}712$ & $46$ & $37{,}739{,}281$ & $2{,}508{,}460$\\
$B(2,2)$ & Proposition~\ref{fourteen} & $46$ & $20{,}146{,}663$ & $1{,}684{,}265$ & $46$ & $36{,}543{,}161$ & $1{,}605{,}289$\\
$B(2,3)$ & Proposition~\ref{fourteen} & $46$ & $20{,}146{,}364$ & $4{,}227{,}454$ & $46$ & $36{,}540{,}861$ & $2{,}505{,}692$\\
$B(2,4)$ & Proposition~\ref{fourteen} & $46$ & $19{,}688{,}768$ & $5{,}913{,}288$ & $46$ & $35{,}637{,}774$ & $2{,}879{,}299$\\
$B(2,5)$ & Proposition~\ref{fourteen} & $46$ & $19{,}688{,}792$ & $2{,}806{,}081$ & $46$ & $35{,}635{,}321$ & $2{,}748{,}308$\\
$B(2,6)$ & Proposition~\ref{fourteen} & $46$ & $19{,}725{,}215$ & $1{,}522{,}636$ & $46$ & $35{,}713{,}162$ & $2{,}752{,}430$\\
$B(3)$ & Proposition~\ref{fourteen} & $44$ & $18{,}842{,}767$ & $2{,}481{,}834$ & $46$ & $37{,}739{,}821$ & $2{,}798{,}927$\\
$B(4)$ & Proposition~\ref{fourteen} & $38$ & $8{,}944{,}861$ & $439{,}271$ & $40$ & $18{,}199{,}648$ & $469{,}777$\\
$B(5)$ & Proposition~\ref{fourteen} & $38$ & $8{,}945{,}408$ & $5{,}287$ & $40$ & $18{,}199{,}939$ & $20{,}974$\\
$C(1)$ & Proposition~\ref{fourteen} & $46$ & $21{,}052{,}905$ & $3{,}167{,}922$ & $46$ & $38{,}669{,}122$ & $3{,}078{,}015$\\
$C(2)$ & Proposition~\ref{fourteen} & $40$ & $9{,}876{,}759$ & $1{,}376{,}250$ & $40$ & $17{,}970{,}392$ & $1{,}418{,}577$\\
$C(3)$ & Proposition~\ref{fourteen} & $40$ & $9{,}877{,}066$ & $351{,}020$ & $40$ & $17{,}970{,}551$ & $412{,}392$\\
$C(4)$ & Proposition~\ref{fourteen} & $40$ & $9{,}877{,}505$ & $689{,}792$ & $40$ & $17{,}970{,}776$ & $17{,}452$\\
$C(5)$ & Proposition~\ref{fourteen} & $40$ & $9{,}878{,}076$ & $3{,}354$ & $40$ & $17{,}971{,}067$ & $26{,}233$\\
\bottomrule
\end{tabular}
\vspace{6pt}
\caption{The twenty formulas. The steps are the derived clauses in the certificate that the solver wrote in our run. All of them were replayed.}\label{sizes}
\end{table}

\section{How the formulas were checked}\label{checks}

Three short programs, \texttt{left.cpp}, \texttt{seven.cpp} and \texttt{cases.cpp}, write the formulas. The solver CaDiCaL~3.1.1 \cite{Cad} found each of them unsatisfiable and wrote a certificate in the LRAT format, which was replayed by a separate program, \texttt{es7.py}. We wrote all twenty formulas from a clean copy of the programs, compared their hash values with the recorded ones, solved them and replayed the full certificates. As a control of the replay program, a certificate was damaged in three ways, and each damaged copy was rejected.

The weak point of such a proof is the claim that every clause is true. This was tested in several ways.
\begin{enumerate}
\item \emph{Second encoding.} An AI system wrote another program, \texttt{second.py}, from the text of the proof, before it read the clauses of the first programs. It is not a blind reconstruction. The system knew the outline of the argument, and the program is built on an encoder from earlier work of ours. It uses some facts that the first programs do not use (Section~\ref{edgesection}). All twenty cases are impossible in this encoding too, with replayed certificates (Table~\ref{sizes}).
\item \emph{Third encoding.} AI systems run by a second author wrote the six cases of Propositions~\ref{left} and~\ref{seven} once more, from the description of the argument and not from the programs. They also wrote their own formulas for the fourteen cases of Proposition~\ref{fourteen}, first with an additional assumption on the ends and then without it. All twenty are impossible in this encoding, with replayed certificates. That program is not in the repository.
\item \emph{Reading.} AI systems run by two of the authors compared each kind of clause in \texttt{left.cpp} and \texttt{seven.cpp} with the facts in Section~\ref{formulas}. For the fourteen other formulas an AI system run by one author did the same, and one run by a second author did it for the programs of an earlier version, which had the additional assumption. Another one, which had not written them, read the clauses of the third encoding, for the fourteen cases only in the version with this assumption. No error was found.
\item \emph{Data.} The clauses of the second encoding were evaluated on sets of points and on systems of signs that satisfy the four-sign rule and the bans. The ranks were computed from a list of all cups and caps. In about $590$ million evaluations no clause was violated. The examples contain systems as in Proposition~\ref{left} with one to four paths, systems as in Proposition~\ref{seven} with three to five paths and $d=2$ or $d=3$, and configurations of the types $A$, $B(2,j)$ with $j\le4$, $C(1)$ and $C(2)$ with two to four ordinary paths. We found no example with $d\ge4$, none of type $C(3)$, and one of type $B(3)$ only without the extra path. For these cases and for larger systems the clauses rest on the written argument.
\item \emph{Exchanges.} The exchanges in the proof of Lemma~\ref{sort} were carried out on $16{,}207$ families of two or three paths in such systems of signs. The claims of the proof were tested at each step, and none failed.
\end{enumerate}
The programs for the last two tests are not in the repository. These checks were made by AI systems, and all encodings share the solver and the replay program. Nothing in this paper has been formalized. The programs, a list of the hash values and a script that repeats the check are at \url{https://github.com/macklpgr/five-cap-heptagon-34}.

\section{The edge lemma and the second encoding}\label{edgesection}

The second encoding uses the facts of Section~\ref{formulas} and the following additional ones. They are not used in the formulas of the proof.

\smallskip\noindent\textbf{Ranks of the other colour.} If $i<j<k$ and $[i,j,k]$ is positive, then $D(i,j)\ge D(i,k)$ and $W(j,k)\ge W(i,k)$. Let a cap end with $w,i,k$. In the four signs of $w<i<j<k$ the second, $[w,i,k]$, is negative and the last, $[i,j,k]$, is positive. So the first, $[w,i,j]$, is negative, and $j$ can replace $k$. The second inequality is the reflection. If $[i,j,k]$ is negative, the same holds with $I,O$ in place of $D,W$.

\smallskip\noindent\textbf{Two ranks of one edge.} Let $\In(y,r,e)$ say that some $x<y$ has $I(x,y)\ge r$ and $D(x,y)\ge e$. Let $\Out(y,r,e)$ say that some $z>y$ has $O(y,z)\ge r$ and $W(y,z)\ge e$. Then $\In(y,r,e)$ and $\Out(y,6-r,4-e)$ exclude each other. Otherwise $[x,y,z]$ would give a cup with six edges or a cap with four edges. If $\In(y,r,e)$ holds and $y<z$, then $I(y,z)\ge r+1$ or $D(y,z)\ge e+1$. A point $y$ is a start if and only if $\Out(y,5,1)$ holds. A start $s$ is positive if and only if $\In(s,2,1)$ holds. It is high if and only if $\In(s,1,2)$ holds. The mirror statements hold for ends.

\begin{lemma}\label{edge}
Let $I(i,j)\ge4$, and let a six-cup of $P$ start strictly after $j$. Then $W(i,j)\ge3$ and $D(i,j)=1$. The mirror statement holds if $O(i,j)\ge4$ and a six-cup of $P$ ends strictly before $i$.
\end{lemma}
\begin{proof}
Let $r$ be the first point of a five-cup with last two points $i,j$, and let $y,z,u,\dots,v$ be the six-cup that starts after $j$.

If $[i,j,y]$ is negative, then $i,j,y,z$ is a cap, since $[j,y,z]$ is negative by nonextension at $y$.

Suppose that $[i,j,y]$ is positive. Then the five-cup continues to $y$, and $j,y$ are the last two points of a six-cup. The triple $[i,j,z]$ is negative. Otherwise the five-cup continues to $z$, and this six-cup has the same endpoints as the cap $r,y,z$, where $[r,y,z]$ is negative by nonextension at the start $y$. The triple $[j,z,u]$ is negative as well. Otherwise $j,z,u,\dots,v$ is a six-cup with the same endpoints as the cap $j,y,v$, where $[j,y,v]$ is negative by nonextension at the end $y$. So $i,j,z,u$ is a cap.

In both cases $W(i,j)\ge3$, and \eqref{sums} gives $D(i,j)=1$.
\end{proof}

The proof is that of \cite[Lemma~5]{G}. It uses only the four signs and the absence of convex heptagons, except for the last inequality. As a further check, a solver refuted the negation of the statement on $W$ and of its reflection for $11$ points, from these two assumptions alone. The certificates were replayed. This program is not in the repository. In the second encoding the lemma has the consequence that $\In(i,4,2)$ excludes a start strictly after $i$.

\section{Limits}\label{limits}

The proof shows that a set of $34$ points without a five-cap and a convex heptagon does not exist. It does not show that eight points meet all six-cups of a smaller set. What the argument gives for sets of any size is that nine points suffice. Suppose that at least ten are needed. There are at most three low ends. Let $G$ be the family of six-cups that contain none of them. Then $\tau(G)\ge7$, and Lemma~\ref{flow} gives a system of seven paths with positive ends, against Lemma~\ref{allpositive}. We do not know whether nine points are needed for some set.

The formulas do not give a better bound. For a set of $33$ points Theorem~\ref{twentyfive} shows only that eight points are needed to meet all six-cups. The argument of Section~\ref{proof} would then give six paths, at most one of which has a low end. To exclude six positive ends one would need Proposition~\ref{left} for five paths and Proposition~\ref{seven} for six paths. We call the corresponding formulas $L(5)$ and $V(6,d)$. The formulas $L(5)$, $V(6,2)$ and $V(6,3)$ are satisfiable in both encodings, while $V(6,4)$ and $V(6,5)$ are unsatisfiable. With five ordinary paths and the extra path, the formulas for $A$, $B(2,3)$, $B(3)$, $C(1)$ and $C(2)$ are satisfiable in both encodings. (The formula for $C(2)$ does not mention the extra path.) A satisfying assignment need not come from a set of points.

The conjectured value of $N(7,5,7)$ is $26$. The gap between $26$ and $33$ remains open.

\section*{Contributions and use of AI}
The mathematics and the text were produced by AI systems run by the authors. AI systems found the proof and checked it. No person has checked it, and the paper has not been peer reviewed.
\begin{itemize}
\item \emph{Mack Grenfell}: GPT-6 Codex found the reduction, the exchange argument and the first programs for all formulas. Claude Opus~5.6 wrote this paper, removed a second external theorem from the argument, rewrote the program for the fourteen cases, solved all formulas again and wrote the second encoding.
\item \emph{Wilhelm Klopp} (Claude Opus~5.6): pointed the other authors to the current bound for this problem, audited the reduction and the clauses, and wrote the third encoding, which covers all twenty formulas.
\item \emph{Dave Askey} (Claude Fable and GPT-6 Codex): brought up the problem.
\item \emph{Josh McStay}, \emph{Johann Klopp}, \emph{James Robert Brisbourne}, \emph{Lorenz K\"obis} and \emph{Lukas Koebis}: the joint work of 24 and 25 December 2026 from which the method came. Their parts are described in \cite{G}.
\item \emph{\LeoName}: joined the common work of the authors on 25 December 2026.
\end{itemize}
The authors are grateful to the authors of \cite{Sch}, \cite{Cu}, \cite{Go} and \cite{Da} for making their work public.

\end{document}